\documentclass[11pt,letterpaper]{article}
\usepackage[margin=1.07in,top=1.02in,bottom=1.05in,headheight=15pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm,mathpazo,microtype,booktabs,xcolor,fancyhdr,tikz,hyperref}
\definecolor{navy}{HTML}{133450}
\definecolor{pine}{HTML}{006A63}
\definecolor{clay}{HTML}{963B20}
\definecolor{graytext}{HTML}{465768}
\hypersetup{colorlinks=true,linkcolor=navy,citecolor=pine,urlcolor=pine,
pdftitle={The cost of intermediate feedback},
pdfsubject={Optimal sequential experiments with noisy multiplicative prefix reports}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{remark}
\DeclareMathOperator{\Cov}{Cov}
\newcommand{\E}{\mathbb E}
\newcommand{\Pp}{\mathbb P}
\newcommand{\ind}{\mathbf 1}

\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\smallhead}[1]{\par\smallskip\noindent{\color{pine}\textbf{#1}}\enspace}
\newcommand{\R}{\mathbb R}

\newcommand{\eps}{\varepsilon}

\newcommand{\kl}{\mathrm{KL}}

\newcommand{\TV}{\mathrm{TV}}
\newcommand{\sg}{\mathrm{sgn}}

\newcommand{\unit}{\operatorname{unit}}
\newcommand{\Dcal}{\mathcal D}
\newcommand{\osc}{\operatorname{div}}
\newcommand{\Rcap}{R_0}
\hypersetup{pdfauthor={Kunal Tyagi}}
\begin{document}\thispagestyle{empty}
\begin{center}
{\color{navy}\LARGE\bfseries The cost of intermediate feedback\par}
\vspace{.45em}
{\large Sharp rates for learning from noisy products along a sequence\par}
\vspace{.55em}
{\normalsize\bfseries Kunal Tyagi}\quad{\small\href{mailto:hello.jay.tyagi@gmail.com}{hello.jay.tyagi@gmail.com}}\par\vspace{.3em}
{\small 1 January 2027}
\end{center}

\begin{abstract}
How many independent checkpoints on one experimental sequence are useful? We study an active learner facing noisy, signed products of unknown linear factors. With $k$ positions, up to $s$ reports per sequence, $R\le k$ batches, fixed dimension $r\ge2$ and uniform probability error $\eps\le1/40$, the minimax number of sequences has order
\[
        k\log^2(2k)+\frac{k^2}{s\eps^2}
                    + R\,(r^k/\eps^2)^{1/R}.
\]
The last term couples accuracy and discovery. At fixed accuracy and unrestricted interaction, additional checkpoints cease improving the order near $k/\log^2(2k)$. We track the dimension explicitly, establish the exact one-batch order, and quantify how the geometry of an initial estimate affects the result. A smooth stopping argument prices information in the analyst's stopping decisions. A separate signed-density bound charges the first opportunity to distinguish a small change at the final position. The upper bound allocates fewer new positions to its most precise batch. Identical one-dimensional report laws can support a different rate under trajectory noise.
\end{abstract}

\section{What does an extra report buy?}

Suppose each proposed sequence can be tested at its end or at several intermediate checkpoints. With an accurate sequence in hand, changing the input at one position and checking several later prefixes gives repeated measurements of that position. Before the sequence is accurate, small errors accumulate and can erase the value of the same checkpoints. We ask how much an active learner spends reaching the first useful sequence, and how that cost interacts with the desired precision.

One motivation is the comparison between process and outcome supervision. An independent simulation for each prefix is a concrete interpretation of the experiment below. At step $i$ draw a sign with conditional mean $\langle u_i,x_i\rangle$, multiply the signs through the requested depth and apply an independent sign of mean $1/2$. Fresh simulations give exactly our report law. For nonnegative factors there is also a survival interpretation, with success probability $3/4$ after surviving all steps and $1/2$ after any failure. The model permits negative factors, continuous controls and shorter queries. It makes no coverage assumption and does not identify a general language model's continuation probabilities with these products.

Jia, Rakhlin and Xie~\cite{jia} compare process and outcome supervision under coverage assumptions. Chen et al.~\cite{online} study online outcome feedback and characterize settings with an exponential separation. Here the experiments themselves are chosen. Even with one report, a learner can choose its stopping length. We charge sequences or input positions, so an independent checkpoint incurs no additional sequence charge. Counting verifier calls would pose a different optimization problem.

At fixed accuracy the obstruction to dense feedback is a squared harmonic sum. Positions near a cut require particularly precise estimates. A long experiment can help at multiple cuts, and the cut at which alignment breaks down depends on unknown parameters. A nested family of smoothly stopped experiments accounts for this overlap. At high precision, an additional issue appears. In the last batch the learner must resolve a small change in the final direction using a prefix designed before that batch returns. This couples the cost of reaching a position to the precision required there.

\smallhead{Provenance.}
The original version of this manuscript established the fixed-dimension, constant-accuracy dense rate and the coarse-hint construction. The related manuscript \emph{How many rounds does learning need?}~\cite{companion} introduced the recurrent realization, signed averaging and speculative extensions. Its revision incorporates the constant-accuracy dense argument and the additive-noise simulation. These shared results are one body of work. We prove the scalar claims here in full. The present treatment makes accuracy and dimension explicit, studies nonuniform hints and tests the role of the joint report law.

\section{Experiment and main results}\label{sec:model}

Fix $k\ge1$ and $r\ge2$. A teacher is a sequence of unknown vectors $u_i\in S^{r-1}$, $1\le i\le k$. A \emph{word} $x=(x_1,\ldots,x_\ell)$ has length $1\le\ell\le k$ and inputs in the closed Euclidean unit ball of $\R^r$. For each requested depth $h\le\ell$, the report $Y_h\in\{-1,1\}$ has law
\begin{equation}\label{eq:law}
  g_h(x)=\prod_{i=1}^h\langle u_i,x_i\rangle,
  \qquad P_h(x)=\Pp_u(Y_h=1\mid x)=\tfrac12+\tfrac14 g_h(x).
\end{equation}
In particular $2Y_h$ estimates $g_h(x)$ without bias. The learner may request up to $s$ distinct depths per word, $1\le s\le k$. A batch is a finite list of words, possibly with repetitions. The learner specifies every word and depth in a batch before observing any answers from that batch. Given the teacher, the past and the current batch, all reports are independent, including those from the same word. The learner can use private randomness and at most $R\ge1$ successive batches.

The protocol counts words $M$ or tokens $B=\sum\ell$, with a bound on every execution path. The two minima are taken separately. Logs are natural unless a base is indicated. The lower bounds allow unrestricted computation. When $s=1$ the learner may end the word at the requested depth. This freedom matters because measurements on short words help prepare longer ones.

For a recurrent realization let $e_0,\ldots,e_k$ be an orthonormal basis and set $T(x)e_{i-1}=\langle u_i,x\rangle e_i$ for $1\le i\le k$, with $T(x)e_k=0$. From $e_0$, summing the noninitial state coordinates after $h$ transitions gives $g_h$. Each transition has operator norm at most one. The state records position and its dimension grows with $k$.

\smallhead{Tasks.}
The following guarantees are required for every teacher. Probabilities and expectations include the learner's randomness and the observed reports.
\begin{enumerate}
\item \textbf{Uniform prediction.} Return $\widehat P$ with $\sup_{h,x}|\widehat P_h(x)-P_h(x)|\le\eps$ for $0<\eps\le1/40$ with probability at least $.99$.
\item \textbf{Recommendation.} Return a length-$k$ word $X$ with $P_k(X)\ge .70$ with probability at least $.99$.
\item \textbf{Advantage.} Return a length-$k$ word $X$ with $\E P_k(X)\ge1/2+\gamma$ for fixed $0<\gamma\le .19$.
\end{enumerate}
Either of the first two tasks implies advantage. For prediction, maximize $\widehat P_k$ on a fixed fine net of the compact domain. The net can be chosen so every teacher attains at least $.749$ there, by uniform continuity in teacher and input. On success the selected probability is at least $.749-.05=.699$, and otherwise at least $.25$. The expectation exceeds $.69$.

\newcommand{\dd}{d_{\!r}}
Write $\lambda=\log(2k)$, $\Rcap=\min(R,k)$, $\dd=r-1$, and use $\delta=\eps$ for prediction and $\delta=1$ for the other two tasks. Let
\[
 A=r^2 k\lambda^2,\qquad
 P=\frac{r^2 k^2}{s\delta^2},\qquad
 J=\Rcap(r^k/\delta^2)^{1/\Rcap}.
\]
The scalar $P$ denotes a budget term only. We use $P_h(x)$ for response probabilities.

\begin{theorem}[Cost of intermediate reports]\label{thm:main}
For each of the three tasks, write $M_*,B_*$ for the separately optimized worst-case budgets. Both $C_*=M_*$ and $C_*=B_*/k$ obey
\begin{equation}\label{eq:main}
 c\left(A+P+r^{1/\Rcap}J\right)
 \ \le C_*\le\ C\left(A+P+r^2 J\right).
\end{equation}
The constants are absolute except for dependence on $\gamma$ for advantage. For $R=1$ both costs have order $r^{k+1}/\delta^2$ with the same convention on constants. For any fixed $r$ the general order is
\[
            k\lambda^2+\frac{k^2}{s\delta^2}
                  +\Rcap(r^k/\delta^2)^{1/\Rcap}.
\]
One design attains the two upper bounds simultaneously.
\end{theorem}

Appendix~\ref{app:tangent} also proves $C_*\ge c\,rJ/(k/R)^{2-2/R}$ for $R\le k$. For constant-accuracy recommendation and bounded integer $k/R$ this matches the rounded upper bound even with growing dimension. The powers of $r$ match on alignment and local estimation. For the interaction term the remaining factor is at most $r^{2-1/\Rcap}$, removed in the single-batch case. Equation~\eqref{eq:main} does not assert a uniform four-parameter equivalence when this term dominates.

\begin{corollary}[Computation]\label{cor:comp}
With exact real arithmetic, shared input prefixes and an iterator over Cartesian suffixes, the upper construction uses $O(M_{\rm des}+L_{\rm des})$ operations apart from explicitly writing input tokens. Here $M_{\rm des}$ counts the designed words and $L_{\rm des}$ their requested signs. A dense token interface can add $O(r B_{\rm des})$ operations. The output uses $O(kr)$ numbers and evaluates a depth-$h$ prediction in $O(hr)$ operations. In particular, for fixed $r$, polynomial $1/\delta$ and $R=\Omega(k/\log(2k))$, the optimal statistical order is achievable in polynomial time.
\end{corollary}

\smallhead{An interaction between accuracy and rounds.}
If $R\ge2$ it is tempting to align in $R-1$ batches and append one refinement batch, retaining the original $R$-batch discovery term. This can be exponentially wrong. With $r=R=2$ and $\eps^{-2}=2^{k/2}$, the necessary number of words is at least $c\,2^{3k/4}$. The sum of the constant-accuracy discovery cost and the local precision cost is at most $O(k^2 2^{k/2})$. Section~\ref{sec:precisionround} gives a matching upper bound by rebalancing the lengths of the batches. Appendix~\ref{app:round} proves necessity by following the distinguishability of the last direction.

\smallhead{What a hint must protect.}
For unit input vectors $v_i$ let $c_i=\langle v_i,u_i\rangle$. When all $c_i>0$ put
\[
 \mathcal L(v)=-\sum_i\log c_i^2,\qquad
 D(v)=\sum_i(1-c_i^2).
\]
Loss of product amplitude is measured exactly by $\mathcal L$. The additive distortion $D$ can be much smaller than $\mathcal L$.

\begin{theorem}[One accurate starting sequence]\label{thm:warm}
Under the hint promise $c_i>0$ and $\mathcal L(v)\le L_0$, uniform prediction in a single batch costs at most
\[
            C e^{L_0}r^2 k^2/(s\eps^2)
\]
words and at most $k$ times as many tokens. If $L_0\ge-\log(.36)$, the lower bound $c r^2 k^2/(s\eps^2)$ holds even with unrestricted interaction. The same lower bound holds under the earlier promise $\sum_i\|v_i-u_i\|^2\le1.8$, for which the upper bound applies with $L_0=\log 100$.
\end{theorem}

Indeed the earlier promise gives $\sum_i(1-c_i)\le .9$, hence $\prod c_i\ge .1$. At total squared distance two, orthogonality is possible. Even strictly positive factors and $D(v)\le2$ need not give a dimension-uniform constant in Theorem~\ref{thm:warm}. Section~\ref{sec:distortion} gives one-batch lower and upper bounds through intermediate distortion.

For $R\ge k$ and fixed $r$, the crossover in the unassisted prediction task is at $s$ of order $k/(\eps^2\lambda^2)$ when this lies within the available range. Very fine accuracy can remove saturation altogether. For fixed accuracy the comparison is as follows, with counts rounded to admissible integers and bounded $L_0\ge-\log(.36)$.

\begin{center}
\renewcommand{\arraystretch}{1.16}
\begin{tabular}{@{}lll@{}}
\toprule
Reports per word & No hint, $R\ge k$ & With hint, $R\ge1$ \\
\midrule
$1$                     & $k^2$                & $k^2$ \\
$k/\lambda^2$          & $k\lambda^2$          & $k\lambda^2$ \\
$k/\lambda$            & $k\lambda^2$          & $k\lambda$ \\
$k$                     & $k\lambda^2$          & $k$ \\
\bottomrule
\end{tabular}
\end{center}

\section{Information at a candidate word}\label{sec:score}

The two lower bounds in the main text permit interaction after every word. Reveal the first $\lfloor k/2\rfloor$ directions and hold them fixed. Reindex the remaining $m=\lceil k/2\rceil$ positions by $1,\ldots,m$. Queries ending in the known part can be simulated with independent randomness. The number of words reaching the unknown part is at most
\[
             N=\min\{M,\lfloor 2B/k\rfloor\}.
\]
One may use just the budget under study in this expression. A lower bound on $N$ gives both word and token bounds.

Use independent Cartesian coordinates $\theta_i\in[-a_0,a_0]^{\dd}$, $a_0=1/(4\sqrt r)$, with scalar density $a_0^{-1}\cos^2(\pi\theta/(2a_0))$. Set
\[
 u_i=(\sqrt{1-\|\theta_i\|^2},\theta_i),\qquad
 J_i^\top J_i=I+\frac{\theta_i\theta_i^\top}{1-\|\theta_i\|^2}
              \preceq \tfrac{16}{15}I
\]
where $J_i$ is the Jacobian. The prior is on the coordinates themselves. Its Fisher information per position is $\dd\pi^2/a_0^2=O(\dd^2)$. Since $J_i^\top u_i=0$, the coordinate gradient obeys
$\|\nabla_i z_i\|^2\le (16/15)(\|x_i\|^2-z_i^2)$ for $z_i=\langle u_i,x_i\rangle$.

Append the recommendation as one final candidate without reports. Pad shorter candidates with zero inputs solely for defining the following quantities on the unknown part.
\begin{equation}\label{eq:dist}
        z_i=\langle u_i,x_i\rangle,\qquad
        a_i=1-z_i^2,\qquad
        D_j=\sum_{i=1}^j a_i,\quad D_0=0 .
\end{equation}
We call $D_j$ the distortion through position $j$. The signal through that position has absolute value at most $e^{-D_j/2}$. In the rest of Sections~\ref{sec:score} and~\ref{sec:causal}, a report at $j$ refers to the original depth $\lfloor k/2\rfloor+j$.

\smallhead{Information of a sign.}
Since $\|\nabla_i z_i\|^2\le (16/15)a_i$, we have $\|\nabla_i a_i\|^2\le5a_i$. Write $g$ for the full signal at the report. The conditional Fisher information for coordinate $i$ is
\begin{equation}\label{eq:sign}
       \frac{\|\nabla_i g\|^2}{4-g^2}
       \le C\,\ind_{\{i\le j\}}\,a_i e^{-D_j}.
\end{equation}
Indeed the squared product excluding position $i$ is at most $e^{1-D_j}$. The information trace is at most $16/45$, since
\[
        \tfrac{15}{16}\|\nabla g\|^2\le
        \sum_{i\le j} a_i\prod_{\ell\le j,\,\ell\ne i}(1-a_\ell)\le1 .
\]
The last sum is the probability of exactly one failure in independent trials with failure probabilities $a_i$. We also use the pathwise bound
\begin{equation}\label{eq:distintegral}
           \sum_{i>a}a_i e^{-D_i}\le e^{-D_a}
\end{equation}
obtained by integrating $e^{-x}$ over consecutive distortion increments.

\smallhead{Information of a transcript.}
Let $S$ denote the gradient in $\theta$ of the log joint density of the prior and transcript, including the seed. Use the seed's own parameter-independent law, counting measure on discrete outcomes and Lebesgue measure on the parameter cube. At fixed seed and fixed outcome path, the learner's inputs and its output are fixed when differentiating the likelihood. Conditional scores have mean zero given the teacher and the past. Thus for deterministic weights $v_i$, $\E\sum_i v_i^2\|S_i\|^2$ is the weighted prior information plus the expectation of the sum of the corresponding weighted conditional Fisher information terms. The same calculation applies to finite stopped experiments by padding with dummy outcomes. We will include any artificial stopping tests among the scored observations.

\begin{lemma}[Localized, weighted van Trees inequality]\label{lem:weighted}
In a finite adaptive experiment on a parameter box with prior vanishing at its boundary, assume the joint density at each fixed observation path is continuously differentiable, with square-integrable score $S$ and the preceding integration conventions. Split coordinates into blocks of dimension $d$, and let a terminal estimate have errors $y_i=\widehat\theta_i-\theta_i$. For nonnegative weights $v_i$ supported on $F$, assume $d\sum_i v_i\ge4\max_i v_i$. Then for any $a>0$,
\[
 \Pp\left(\sum_{i\in F}\|y_i\|^2\le a\right)\ge p
 \quad\Longrightarrow\quad
 \E\sum_i v_i^2\|S_i\|^2\ge
    \frac{p\,d^2}{8a}\left(\sum_i v_i\right)^2.
\]
The event need not be observable.
\end{lemma}
\begin{proof}
Set $f=(1+\sum_{i\in F}\|y_i\|^2/a)^{-1}$ and $V_i=v_i f y_i$. At fixed data
\[
 -\osc_\theta V
  = fd\sum_i v_i-\frac{2f^2}{a}\sum_i v_i\|y_i\|^2
  \ge f\bigg(d\sum_i v_i-2\max_i v_i\bigg).
\]
The vector field is bounded. Integration by parts as in van Trees~\cite{vt} and Cauchy--Schwarz give
\[
 \tfrac d2\Big(\sum_i v_i\Big)\E f
 \le \E\langle V,S\rangle
 \le \left(a\,\E f\ \E\sum_i v_i^2\|S_i\|^2\right)^{1/2}.
\]
Use $f^2\sum_{i\in F}\|y_i\|^2\le af$ and $\E f\ge p/2$. This argument integrates the unconditional joint density.
\end{proof}

For the product experiment, project the last $\dd$ coordinates of
$\sg(x_{i,1})x_i/\|x_i\|$ onto the prior cube, using any cube point at zero and the first spatial coordinate for orientation. Then $\|y_i\|^2\le 2a_i$. If $|z_i|\le1/2$, the cube diameter is at most $1/2$. Otherwise the tail inner product has absolute value at most $1/4$, so the first coordinate determines the correct sign. Convex projection cannot increase the squared distance to the true point, bounded before projection by $2(1-|z_i|/\|x_i\|)$. Thus for an event of terminal distortion at most $A_0$ on $F$ the lemma gives
\begin{equation}\label{eq:weighted}
 \E\sum_i v_i^2\|S_i\|^2\ge
       \frac{p\,\dd^2}{16A_0}\left(\sum_i v_i\right)^2 .
\end{equation}

\begin{corollary}[Constant-accuracy precision]\label{cor:precision}
Advantage requires $N\gtrsim_\gamma r^2 k^2/s$.
\end{corollary}
\begin{proof}
We have $\E g_k(X)\ge4\gamma$ and $|g_k(X)|\le e^{-D_m/2}$. Thus $\Pp(D_m\le2\log(1/(2\gamma)))\ge2\gamma$. Use unit weights in~\eqref{eq:weighted} for $m\ge4$. The information trace is at most $C(\dd^2 m+sN)$, proving the result for large enough $k$ depending only on $\gamma$.

For bounded $k$ reveal all but the last direction and give it the uniform spherical law. Only a report at depth $k$ has any information about this direction. At a fixed transcript write the recommended signal as $g=\langle u_k,z\rangle$, $\|z\|\le1$. On the sphere $\Delta g=-\dd g$ and $\|\nabla g\|\le1$. Integrating by parts against the likelihood and applying Cauchy--Schwarz yields
$\dd\,\E g=\E\langle\nabla g,S_{\rm sph}\rangle\le(\E\|S_{\rm sph}\|^2)^{1/2}$,
where $S_{\rm sph}$ is the tangent likelihood score. The one-report trace is bounded by a constant, giving $N\gtrsim_\gamma\dd^2$. Equivalently, the Laplacian identity follows by summing the second derivatives of $g$ on unit speed great circles along an orthonormal tangent basis.
\end{proof}

\section{The cost of approaching a usable prefix}\label{sec:causal}

\begin{proposition}\label{prop:causal}
Even with a report at every depth and interaction after every word, advantage requires $N\gtrsim_\gamma r^2 k\log^2(2k)$.
\end{proposition}

Consider a cut after position $h$. If a candidate aligns a long segment ending at the cut, it estimates many directions well simultaneously. Lemma~\ref{lem:weighted} lets us price this event with weights that increase near the cut. Two issues prevent us from simply stopping at the first aligned word. The stopping decision depends on the unknown teacher, and long words may provide information at many different cuts. We first construct a smooth random test whose information cost we can pay. We then use a family of stopped runs to control how many cuts can benefit from a single word.

It suffices to consider large $k$ and $N\le \dd^2 k^3$. Recall $\lambda=\log(2k)$. Throughout this section set
\[
                 T=12,\qquad L=50\lambda,\qquad q=\lceil50(\lambda+\log r)\rceil .
\]

\subsection{Accounting for the stopping decisions}

For a sum $d$ of a fixed subset of the current distortions $a_i$, consider a Bernoulli test with probability of stopping
\begin{equation}\label{eq:gate}
 \rho_H(d)=\cos^{2q}\!\left(\frac{\pi}{2}
       \left[\frac{d-H}{H}\right]_{0}^{1}\right),
 \qquad H\in\{T,L\},
\end{equation}
where $[\,\cdot\,]_0^1$ denotes clipping to $[0,1]$. It stops surely for $d\le H$ and never for $d\ge 2H$. The analyst applies the test to the proposed word before the learner receives any reports. If it stops, the terminal candidate is that word. Otherwise the learner continues unchanged. These tests serve only to analyze the original experiment. The learner never sees the test outcomes or the unknown parameters.

\begin{lemma}[Smooth stopping and information]\label{lem:gates}
In the experiment of Lemma~\ref{lem:weighted}, insert at most $J_0$ analyst-side binary tests along any path, stopping at the first positive outcome. Each uses a fresh coin with success probability~\eqref{eq:gate} with integer $q\ge2$. The positive threshold $H$ and the function $d$ are fixed at each history. Let $d$ be continuously differentiable and
$G=\sup\|\nabla d\|^2/H^2$ over all transition regions $H<d<2H$. Then the extra information trace from the tests themselves is at most
\[
              C q^2 G\, (1+J_0 e^{-q}).
\]
In particular $q\ge\log(2J_0)$ gives an order $Gq^2$ bound. These are costs of observed binary tests in the stopped experiment. The information of genuine observations must still be computed along the surviving paths.
\end{lemma}
\begin{proof}
For a single test put $\rho=\rho_H(d)$ and $t=\pi(d-H)/(2H)$ on its transition. Then $1-\cos^{2q}t\ge\sin^2t$ gives
\[
 \frac{(\rho'_H(d))^2}{\rho(1-\rho)}
       \le \frac{\pi^2 q^2}{H^2}\rho^{1-1/q}.
\]
If $\rho\ge e^{-q}$ the last power is at most $e\rho$, and otherwise at most $e\,e^{-q}$. The conditional trace costs at most $Cq^2 G(\rho+e^{-q})$. At a deterministic point the score of the realized outcome is zero. The two outcome probabilities are continuously differentiable, with zero derivative at any zero. Products of path probabilities therefore meet the integration conditions in this finite experiment, assuming the original scores are square integrable. Recording the generating uniform itself could violate regularity. We record only the test outcome.

The expected sum of the conditional stop probabilities at attempted tests equals the expected number of positive results and is at most one. Orthogonality of successive scores proves the claim.
\end{proof}

In our application $\|\nabla d\|^2\le5d$ and $H\ge12$, so $G=O(1)$. There are at most $J_0=2k(N+1)$ tests. Our choice of $q$ dominates $\log(2J_0)$, including for growing dimension. The trace contributed by the tests is therefore
\begin{equation}\label{eq:gateinfo}
 O\big((\lambda+\log r)^2\big)=O(\dd^2\lambda^2).
\end{equation}
Ignoring the dimension in the number of potential tests would fail to justify this step for unbounded $r$.

\subsection{Coupled runs on nested intervals}

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=.91cm,y=.79cm,font=\small]
\fill[navy!9] (0,2.4) rectangle (12,3);
\fill[pine!22] (6,2.4) rectangle (7.5,3);
\draw[navy,thick] (0,2.4) rectangle (12,3);
\foreach \x in {6,7.5,9,10.5} \draw[navy] (\x,2.4)--(\x,3);
\node at (3,2.7){parent interval $I=(a,b]$};
\node[pine] at (6.75,2.7){$J$};
\foreach \x/\lbl in {0/a,6/h,7.5/{h+w},12/b}
 \node[above] at (\x,3){$\lbl$};
\draw[pine,thick] (0,2.2)--(0,2.03)--(6,2.03)--(6,2.2);
\node[pine,below] at (3,2.03){1. Relative test on $D_h-D_a$ at $T$};
\draw[clay,thick] (-.45,1.27)--(-.45,1.1)--(7.5,1.1)--(7.5,1.27);
\node[clay,below] at (3.53,1.1){2. Absolute test on $D_{h+w}$ at $L$};
\node[align=center,draw=navy!40,rounded corners,fill=navy!4,inner sep=5pt] at (10,.77)
{Both pass\\$\downarrow$\\Inherited tests\\$\downarrow$\\Genuine reports};
\end{tikzpicture}
\caption{A child's two tests precede all inherited tests. The absolute distortion starts at the beginning of the unknown suffix, possibly before $a$. A positive test stops the analysis before a measurement.}\label{fig:tests}
\end{figure}

The root interval is $(0,m]$. For an interval $I=(a,b]$ of size $n=b-a>\lambda^{16}$, put $w=\lfloor\sqrt n\rfloor$. Form disjoint children $J=(h,h+w]$ with
\[
          h=a+\lceil n/2\rceil+jw,\qquad j=0,1,\ldots,\quad h+w\le b .
\]
The total length $U$ of the children is at least $n/3$ for large $k$. Stop subdividing when $n\le\lambda^{16}$. For large $k$, the root is internal and each leaf has size at least $\lambda^8/2$. All nodes at the same level have the same size. The large cutoff exponent merely makes the accumulated error terms negligible.

The root run is the original experiment. To define a child's run, insert two tests at every candidate, including the final recommendation, \emph{before} all tests inherited from the parent.
\begin{enumerate}
\item Test $D_h-D_a$ with threshold $T$. Denote by $G_J$ the event that this test stops the run.
\item If still running, test $D_{h+w}$ with threshold $L$.
\end{enumerate}
If neither test stops, perform the inherited tests in their original order. If none stops, accept the final recommendation or take the genuine reports on the current word, as appropriate. A run contains at most two tests per nonroot level per candidate. Couple all runs with the same teacher, seed, genuine reports and inherited coins until they separate. In particular, at a parent's last candidate, a child that has reached it still has the opportunity to perform its own two tests.

For a node $I=(a,b]$ define
\[
 \Pi_I=\Pp\{D_b\le2L\text{ at its terminal candidate}\},\qquad
 W_I=\E\sum_{\text{words receiving genuine reports in }I} e^{-D_a}.
\]
At the root, $W_{\rm root}\le N$ and $\Pi_{\rm root}\ge4\gamma-e^{-L}$ by the signal bound.

\begin{lemma}[Two consequences of nesting]\label{lem:nesting}
For every internal node $I$,
\begin{align}
       \Pi_I &\le \Pp(G_J)+\Pi_J &&\text{for every child }J,\label{eq:inherit}\\
       \sum_{J\text{ child of }I} W_J&\le e^{-T}W_I+kN e^{-L}.\label{eq:discount}
\end{align}
\end{lemma}
\begin{proof}
On a parent success, an earlier stop by the child's first test gives $G_J$. A stop by its second test already gives $D_{h+w}\le2L$. If the child reaches the parent's last candidate, then $D_{h+w}\le D_b\le2L$. This proves~\eqref{eq:inherit}.

A word reaching genuine reports in the child also reaches them in the parent. It satisfies
\begin{equation}\label{eq:pass}
               D_h>D_a+T,\qquad D_{h+w}>L .
\end{equation}
For a fixed parent word, at most one disjoint child has $D_h\le L<D_{h+w}$. Its discount is bounded by $e^{-T}e^{-D_a}$. All other children receiving reports have $D_h>L$, so each has discount at most $e^{-L}$. Sum over words and take expectations.
\end{proof}

The different thresholds have separate roles. The relative test ensures a fixed contraction in~\eqref{eq:discount} regardless of the distortion already present at $a$. The absolute test limits how many children can still use low-distortion measurements.

\subsection{How many cuts can use one word?}

\begin{lemma}[Harmonic weights]\label{lem:harmonic}
For every internal node $I$ with child width $w$,
\begin{equation}\label{eq:weightedcost}
 (\log n)^2\sum_J w\,\Pp(G_J)
 \le C\left(\frac{W_I}{\dd^2}+\frac{n}{w}+\frac{n\lambda^2}{w^2}+k^7 e^{-L}\right).
\end{equation}
\end{lemma}
\begin{proof}
Use the child's stopped transcript in Lemma~\ref{lem:weighted} with
\[
      F=(a,h],\qquad v_{i,J}=\frac{\ind_{\{a<i\le h\}}}{\max(w,h-i+w)} .
\]
On the support these weights equal $1/(h-i+w)$. Their sum is at least $\log(1+(h-a)/w)\ge c\log n$, their maximum is at most $1/w$ and the sum of their squares is at most $C/w$. On $G_J$ the final distortion on $F$ is at most $2T$. Thus, writing $S^J$ for the child's score,
\[
          c(\log n)^2\Pp(G_J)\le
               \E\sum_i v_{i,J}^2\|S_i^J\|^2/\dd^2 .
\]
All information costs in this section are now divided by $\dd^2$. Multiply by $w$ and sum over children. Before multiplication the prior costs $O(1/w)$ per child and all artificial tests together cost $O(\lambda^2/w^2)$ by Lemma~\ref{lem:gates}. These give the second and third terms of~\eqref{eq:weightedcost}.

It remains to bound the genuine reports. By score orthogonality we are summing conditional informations. We can compare these pathwise in the coupling of runs. Terms from depths with $D_j>L$ contribute at most $C k^7 e^{-L}$ by~\eqref{eq:sign}. After normalization this crude bound allows $\dd^2 k^3$ words, $k$ children, $k$ depths, $k$ coordinates and the outside multiplier $w\le k$.

Fix any parent word receiving reports and put
\[
                   t=\max\{0\le j\le m:D_j\le L\}.
\]
Only children with $h+w>t$ can receive reports from this word, by~\eqref{eq:pass}. For each $a<i\le t$,
\begin{equation}\label{eq:harmonicsum}
 \sum_{J:\ h\ge i,\ h+w>t}\frac{w}{(h-i+w)^2}
      \le \frac{2}{t-i+1}.
\end{equation}
Indeed the first denominator before squaring is at least $d_*=\max(w,t-i+1)$, and successive denominators are separated by at least $w$. The series is bounded by $w/d_*^2+1/d_*$ by integral comparison.

Coordinate $i$ can appear in at most $t-i+1$ reports at depths $j\le t$ on this word. Each contributes at most $C a_i e^{-D_i}$ by~\eqref{eq:sign}. Multiplication by~\eqref{eq:harmonicsum} cancels the report count. Summing over $i>a$ costs at most $C e^{-D_a}$ by~\eqref{eq:distintegral}. Summing over parent words and taking expectations gives the term $C W_I/\dd^2$. No independence of sibling runs is needed.
\end{proof}

\subsection{Closing the recursion}

\begin{proof}[Proof of Proposition~\ref{prop:causal}]
First bound the probability of success at a leaf $I=(a,b]$. Apply Lemma~\ref{lem:weighted} via~\eqref{eq:weighted} with unit weights on $I$ and $A_0=2L$. After division by $\dd^2$ the prior and tests contribute $O(n+\lambda^2)$. Every word reaching genuine reports at this nonroot node satisfies $D_b>L$ by its second test. Depths beyond $b$ therefore cost at most $C k^2 e^{-L}/\dd^2$ per word. For depths in $I$, the total information about coordinates in $I$ is at most $C n e^{-D_a}/\dd^2$ per word by~\eqref{eq:sign} and~\eqref{eq:distintegral}. Earlier reports contribute zero. Consequently
\begin{equation}\label{eq:leaf}
         \Pi_I\le C L\left(\frac{W_I}{\dd^2 n}+\frac1n+
                     \frac{\lambda^2}{n^2}+\frac{k^5 e^{-L}}{n^2}\right).
\end{equation}

Put $\Phi_I=W_I/(\dd^2 n\log^2 n)$. Denote the uniform averages of $\Pi_J,\Phi_J$ over children of $I$ by $\overline{\Pi}_I,\overline{\Phi}_I$. At an internal node, average~\eqref{eq:inherit}, use~\eqref{eq:weightedcost} and divide by $U\log^2 n$. The result, together with~\eqref{eq:discount}, is
\begin{align}
      \Pi_I &\le C \Phi_I+\overline{\Pi}_I+O(\lambda^{-7}),\label{eq:iterateP}\\
      \overline{\Phi}_I &\le \sigma \Phi_I+O(k^{-30}),
                 \qquad \sigma=30e^{-T}<1/64. \label{eq:iterateQ}
\end{align}
Indeed $U\ge n/3$, $w\ge\lambda^8/2$ and $\log w\ge(\log n)/3$. The coefficient in the second line is at most $e^{-T}n\log^2 n/(U\log^2 w)$. At the leaves,~\eqref{eq:leaf} and $\lambda^8/2\le n\le\lambda^{16}$ give
\[
           \Pi_I\le C\lambda\log^2\lambda\, \Phi_I+O(\lambda^{-7}) .
\]

Let $\ell$ be the common leaf depth. Since $\tfrac12\log n-\log 2\le\log w\le\tfrac12\log n$,
\[
  \log_2\!\left(\frac{\log m}{16\log\lambda+2}\right)
          \le \ell=O(\log\lambda).
\]
At depth $d$, the mean of $\Phi_I$ is at most $\sigma^d \Phi_{\rm root}+O(k^{-30})$ by~\eqref{eq:iterateQ}. Iterate~\eqref{eq:iterateP} and use the leaf bound to obtain
\[
 \Pi_{\rm root}
 \le \left(\frac{C}{1-\sigma}
            +C\lambda\log^2\lambda\,\sigma^\ell\right)\Phi_{\rm root}+o(1).
\]
The second coefficient tends to zero since $\sigma^\ell\le((16\log\lambda+2)/\log m)^6$. The root probability is at least $4\gamma-o(1)$, so $N\ge W_{\rm root}\gtrsim_\gamma r^2 m\log^2 m$. This proves the proposition.
\end{proof}

\section{Constant-accuracy discovery}\label{sec:upper}

The learner keeps a committed prefix and a provisional draft. It checks the draft, improves any positions that pass, and extends the word, all in one batch. Since the learner has to order the extension measurements before seeing the checks, it pays for every possible retained length. This part of the strategy follows~\cite{companion}. The next steps control the total error of the committed directions without spending order $k$ words per direction.

\smallhead{Accuracy criterion.}
For a sequence of unit estimates $v$ write $\Dcal(v)=\sum_i\|v_i-u_i\|^2$ over its positions. If $\Dcal(v)\le .01$, each correlation is positive and every subproduct is at least $1-\Dcal(v)/2$. For any prefix of a completed estimate,
\[
   \left\|\bigotimes_{i\le h}v_i-\bigotimes_{i\le h}u_i\right\|_F^2
      =2\left(1-\prod_{i\le h}\langle v_i,u_i\rangle\right)\le\Dcal(v).
\]
The tensor of any allowed inputs has Frobenius norm at most one. Substitution of $v$ in~\eqref{eq:law} therefore gives uniform error at most $.025$, and the word of estimates has probability at least $.74875$. We often normalize a raw vector $z$ to $\unit(z)$, choosing an arbitrary fixed unit vector at zero. The triangle inequality gives
\begin{equation}\label{eq:norm}
       \|\unit(a u+e)-u\|\le 2\|e\|/a
       \qquad (a>0,\ \|u\|=1).
\end{equation}

\subsection{Revising a prefix while its length changes}

Set $H=\lceil k/\Rcap\rceil+1$. In $\lfloor\Rcap/r\rfloor$ prespecified batches take $H_b=H$, and in the others $H_b=H-1$. These few enlarged batches compensate for failed validations. Initially the committed length $p$ and draft length $t$ are zero. Each batch increases $p$ by an amount in $[0,H]$, and $0\le t\le H$. Each new commitment stores an original unit estimate with target squared error at most $c_0/H$. Here $c_0$ is a sufficiently small absolute constant. We also keep separate estimates for aligned intervals of positions. These intervals are defined using the position numbers, independently of which earlier batches committed them.

Use widths $w=H\,2^j$, $j=0,1,\ldots$, with endpoints $e$ that are positive multiples of $w$. In the first batch starting with $p\ge e+w$, revise all directions of $(e-w,e]$ in parallel with the other work. This revision, called a refresh, uses only the committed estimates available at the start of the batch. It becomes available at the end of the batch. The target total squared error for the interval is
\begin{equation}\label{eq:eta}
                   \eta_w=c_0\left(\lambda^{-1}+\sqrt{w/k}\right).
\end{equation}
Each interval is refreshed at most once. At any current committed length $p$, including after the final update, all intervals with $e+w\le p-H$ have been refreshed. Indeed the previous batch started with at least $p-H$ commitments.

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=.73cm,y=.71cm,font=\small]
\foreach \y/\label in {2/4H,1/2H,0/H}{
\node[left] at (0,\y+.31){$\label$};
\draw[graytext!35] (0,\y) rectangle (16,\y+.62);}
\foreach \x in {4,8,12} \draw[graytext!45] (\x,2)--(\x,2.62);
\foreach \x in {2,4,...,14} \draw[graytext!45] (\x,1)--(\x,1.62);
\foreach \x in {1,2,...,15} \draw[graytext!45] (\x,0)--(\x,.62);
\foreach \x in {0,4} \filldraw[draw=pine,fill=pine!17] (\x,2) rectangle (\x+4,2.62);
\filldraw[draw=pine,fill=pine!17] (8,1) rectangle (10,1.62);
\filldraw[draw=pine,fill=pine!17] (10,0) rectangle (11,.62);
\filldraw[draw=navy,fill=navy!14] (11,0) rectangle (13,.62);
\filldraw[draw=clay,fill=clay!18] (13,0) rectangle (14,.62);
\draw[navy,dashed] (13,-.3)--(13,2.8) node[above]{$p=13H$};
\node[above,pine] at (4,2.7){refreshed intervals};
\draw[navy] (11,-.15)--(11,-.36)--(13,-.36)--(13,-.15);
\node[below,navy] at (11.8,-.36){originals};
\node[clay,below] at (14.3,-.36){draft};
\end{tikzpicture}
\caption{A valid cover after an update with earlier commitment length $12H$. At width $w$ a refresh ending at $e$ required $e+w$ commitments at the start of a batch. At most a constant number of pieces per scale enter the current prefix.}\label{fig:cover}
\end{figure}

\begin{lemma}[A cover at every committed length]\label{lem:cover}
If all available estimates meet their targets, the learner can assemble the committed prefix with total squared error at most $.0025$, at every update.
\end{lemma}
\begin{proof}
Start with a dyadic root of width $H$ times a power of two covering $(0,k]$. Drop nodes disjoint from $(0,p]$. Accept any contained node whose refresh is available. Split any other intersecting node into halves, except that at width $H$ use the original individual commitments for the remaining positions.

At width $w$ an intersecting node needing further work either straddles the cut at $p$ or ends at $e>p-w-H$. There are at most four such nodes, since $w\ge H$ and endpoints are spaced by $w$. At most eight refreshed intervals are therefore used at each scale, and at most $4H$ original commitments are used in total. There are $O(\lambda)$ relevant scales and $\sum_{w\le k}\sqrt{w/k}=O(1)$ over these widths. The sum of the budgets in~\eqref{eq:eta} and the original errors is bounded by a constant times $c_0$. Choose $c_0$ sufficiently small.
\end{proof}

\subsection{Measurements made in one batch}\label{sec:batch}

Let $v_1,\ldots,v_p$ be the assembled committed prefix and $v_{p+1},\ldots,v_{p+t}$ the old draft. Use $C_r=C r$ with a sufficiently large absolute $C$ and round all repeat counts up. All groups of measurements below use fresh independent reports, even for coincident inputs. Apart from the refreshes, one terminal report per word suffices.

\smallhead{Check the draft and improve its directions.}
For $i=p+1,\ldots,p+t$, measure the old word through $i$ with $C_r H\lambda$ repeats. Average the doubled signs to obtain a validation value. In separate words replace only the last vector by each of the $r$ coordinate vectors and use $C_r H\lambda$ repeats per coordinate. The vector of means, after normalization, is the proposed original commitment for position $i$. Its raw mean is $u_i$ multiplied by the product through $i-1$ in the old word.

\smallhead{Prepare all extensions.}
For every possible number $0\le d\le t$ of dropped draft positions use as base the old inputs through $p+t-d$, before any improvement. Define
\begin{equation}\label{eq:table}
      m_d=\max(0,\min(H_b-d,k-p-t+d)),\qquad
      n_{d,j}=\big\lceil C_r r^{(H_b-d-j)/2}\big\rceil
      \quad(1\le j\le m_d).
\end{equation}
For each $j$, append all $r^j$ coordinate suffixes of length $j$ to the base, with $n_{d,j}$ copies per suffix. Form the array $Y_{d,j}$ of average doubled signs. If the base has true product $A$ and $u'_1,\ldots,u'_{m_d}$ are the subsequent true directions, the mean array is $A\bigotimes_{\ell\le j}u'_\ell$.

\smallhead{Refresh all due intervals.}
In every due interval of width $w$, set $b_w=\min(s,w)$. For each position $i$ in that interval and each coordinate vector, follow the assembled committed prefix except for replacing position $i$ by that vector. End the word at $i+b_w-1$ and request a report at every depth from $i$ to that endpoint. These inputs are available since at least $w$ committed positions follow the interval. Use
\begin{equation}\label{eq:refresh}
               n_w=\left\lceil\frac{C_r(w+\lambda)}{b_w\eta_w}\right\rceil
\end{equation}
copies per coordinate. For each coordinate average the doubled signs over copies and depths. The resulting raw vector has conditional mean
\begin{equation}\label{eq:mult}
       u_i\cdot\frac1{b_w}\sum_{h=i}^{i+b_w-1}
               \prod_{\ell\le h,\,\ell\ne i}\langle u_\ell,v_\ell\rangle .
\end{equation}
The products may vary across depths. Their average is common to all coordinate variants. Normalize each vector and store the interval.

\smallhead{Update after receiving the reports.}
Keep the longest initial part of the draft with every validation at least $.85$. Let $d$ be the number dropped, commit the improved estimates for the surviving positions, and set $p'=p+t-d$. Use only the extension arrays for this $d$. In increasing order of $j$, contract $Y_{d,j}$ along its first $j-1$ axes against the already decoded new directions $v'_1,\ldots,v'_{j-1}$. Normalize the resulting vector to obtain $v'_j$. Before normalization it has the form
\begin{equation}\label{eq:contract}
   A\left(\prod_{\ell<j}\langle v'_\ell,u'_\ell\rangle\right)u'_j+e_j,
   \qquad
   \E[\|e_j\|^2\mid\text{past},d,Y_{d,<j},u]\le \frac{4r}{n_{d,j}} .
\end{equation}
The contraction uses a unit tensor independent of the current array's noise. The choice of $d$ precedes inspection of the extension arrays. Each entry of the current array has variance at most $4/n_{d,j}$.

The new state has committed length $p'$ and draft length $m_d$. If their sum is $k$, assemble the updated committed cover and append the new draft to return the answer. Otherwise repeat up to $\Rcap$ batches. On failure to finish, return a default answer.

\subsection{Accuracy of the commitments}

First bound the noise of every measurement used to construct a committed cover. These bounds concern errors around conditional means, even on a history with inaccurate estimates. By conditional Hoeffding bounds and a union bound over at most $\Rcap H\le3k$ checked positions, with probability at least $.999$ every validation is within $.05$ of its true mean and every raw improvement vector has squared noise at most $.80^2c_0/(4H)$. For improvements use a $1/2$-net of size $5^r$ as below. The bound per vector is $2\cdot5^r\exp(-c C r\lambda)$, with the fixed $c_0$ absorbed in $c$. This uses $C_r H\lambda$ copies per coordinate.

For a due interval stack the $rw$ raw noise coordinates of its refresh in a vector $E$. For every fixed unit $z\in\R^{rw}$, conditional independence and Hoeffding give
\[
   \Pp\{|\langle z,E\rangle|\ge t\mid\text{past},u\}
           \le 2\exp(-c\,n_w b_w t^2).
\]
A Euclidean $1/2$-net of the unit sphere has size at most $5^{rw}$ by packing disjoint balls of radius $1/4$ inside a ball of radius $5/4$. Its maximum absolute projection bounds $\|E\|/2$ from above. Consequently
\[
   \Pp\{\|E\|^2>\eta_w/16\mid\text{past},u\}
      \le 2\cdot5^{rw}\exp(-c\,n_w b_w\eta_w/64)
      \le (2k)^{-12}
\]
for sufficiently large $C_r$. There are at most $2k$ possible refreshes, each requested at most once. Summing the conditional failure bounds at their scheduled times gives total failure probability below $.001$. This whole-interval estimate avoids a separate high-confidence requirement at each coordinate.

On the joint event, induct on the batches. The old committed cover has squared error at most $.0025$ by Lemma~\ref{lem:cover}. Every retained old draft prefix has true product at least $.80$, by validation. Hence the preceding product for each retained improvement is at least $.80$, and~\eqref{eq:norm} gives its target squared error $c_0/H$. Each refresh multiplier in~\eqref{eq:mult} is above $.99$. Normalization multiplies the sum of squared errors by at most $4/.99^2$, so every refresh meets~\eqref{eq:eta}. This closes the induction. The base for the chosen extension likewise has product at least $.80$.

\subsection{Progress and the last draft}

We give the discard argument of~\cite{companion} to account for variable-length progress. The new point is that a saved part of a draft will still validate after changing the committed cover.

For each chosen draft of size $m_d$, let $h_*$ be the largest $h\le m_d$ for which $\sum_{j\le h}\|e_j\|^2\le\delta_0$, where $\delta_0=10^{-4}$, and put $Z=m_d-h_*$. Define this noise statistic also when prior commitments have failed. If $A\ge .80$, the first $h_*$ decoded directions have total squared error at most $.0025$. Indeed, as long as the preceding error is at most $.0025$, the next multiplier in~\eqref{eq:contract} is at least $.75$. The bound $4\delta_0/.75^2<.0025$ closes the induction. These directions and the next committed cover together have total squared error at most $.005$ on the commitment event. Their true prefix signals exceed $.99$, so all $h_*$ pass the following checks.

We need to lose fewer than one position per batch on average even as $r$ grows. Use the concentration of contracted vectors. Conditional on the preceding contraction arrays and on $d$, the noise projected on any fixed unit vector is a weighted sum of independent centered entries with total squared weights one. The $1/2$-net argument used for refreshes and Hoeffding give, with $l=H_b-d-j\ge0$,
\[
 \Pp(\|e_j\|^2>c_1 r^{-l/4}\mid\text{past},d,u,Y_{d,<j})
 \le 2\cdot5^r\exp(-c C c_1 r^{1+l/4}).
\]
Choose $c_1$ sufficiently small that $\sum_{l\ge0} c_1 2^{-l/4}\le\delta_0$. Summing over $l\ge a$ bounds $\Pp(Z>a\mid\text{past},d,u)$. In particular
\[
 \E[Z\mid\text{past},d,u]\le
   \sum_{l\ge0}2(l+1)5^r\exp(-c C c_1 r^{1+l/4})
     \le 10^{-5}/r
\]
for large enough absolute $C$, since $r^{l/4}\ge1+(\log 2)l/4$. Empty drafts have $Z=0$.

Over $t_0$ planned batches, using $\lfloor t_0/r\rfloor$ enlarged extensions, Markov and integrality show
\[
 \Pp\left(2\sum Z>\lfloor t_0/r\rfloor\right)
     \le \frac{2\cdot10^{-5} t_0}{r(\lfloor t_0/r\rfloor+1)}
     \le 2\cdot10^{-5}.
\]
The sum counts generated drafts only. On the commitment event actual discards are bounded by this sum of $Z$. If the horizon never truncates an extension, each batch adds at least $H_b-2d$ positions, even if $d>H_b$. Thus when $t_0=\Rcap$, failure to finish contradicts the bound
\[
     \sum_b H_b-2\sum d
           \ge \Rcap(H-1)+\lfloor\Rcap/r\rfloor-\lfloor\Rcap/r\rfloor\ge k .
\]
A truncation at the horizon itself finishes the procedure.

Whether a draft first reaches the horizon is determined before reading its extension arrays. Conditional on that decision and history, the probability $Z>0$ is at most $10^{-5}/r$. Multiplying by the probability of first finishing at each possible batch and summing costs at most $10^{-5}/r$ in total. The noise bounds used here never condition on future successful validations. A union bound gives probability above $.99$ of completion with total squared error at most $.005$.

\subsection{Worst-case cost}

The extension arrays in one batch, including every unread alternative, cost at most
\[
       \sum_{d=0}^{t}\sum_{j=1}^{m_d} r^j n_{d,j}
          \le K C_r\sum_{d=0}^{t} r^{H_b-d}
          \le K' C_r r^{H_b} .
\]
Since at most a $1/r$ fraction of batches use $H_b=H$, their total is $O(\Rcap r^H)=O(r^2\Rcap r^{k/\Rcap})$. Checks and improvements cost $O(r^2 kH\lambda)$ in all. For $H\le\lambda$ this fits $O(r^2 k\lambda^2)$. For $H>\lambda$, $r^2 kH\lambda\le r^2\Rcap H^3=O(\Rcap r^H)$ since $\sup_{r\ge2,H\ge2} H^3/r^{H-2}<\infty$.

At each width at most $k$ positions are refreshed. By~\eqref{eq:refresh}, the refresh cost divided by $r^2 k$ is bounded up to a constant by
\begin{equation}\label{eq:refreshcost}
    \sum_{w\le k}\left[
       1+(1+\lambda/w)(1+w/s)\min\{\lambda,\sqrt{k/w}\}
           \right]=O(\lambda^2+k/s),
\end{equation}
where $w$ runs over $H,2H,4H,\ldots$. There are $O(\lambda)$ widths. The constant and $\lambda/w$ terms inside the expanded product contribute $O(\lambda^2)$ by $\sum_w1/w=O(1)$. The $w/s$ term contributes $O(k/s)$ by $\sum_w\sqrt{kw}=O(k)$. The cross term contributes at most $O(\lambda^3/s)=O(k/s)$.

\section{Local refinement from a hint}\label{sec:warm}

\begin{proof}[Proof of Theorem~\ref{thm:warm}]
\smallhead{A single batch.}
For each position $i$ put
\[
   b_i=\min(s,k-i+1),\qquad S_*=\sum_{i=1}^k b_i^{-1/2},
   \qquad n_i=\left\lceil\frac{C r e^{L_0} S_*}{\eps^2\sqrt{b_i}}\right\rceil.
\]
Replace the $i$th hinted vector by each of the $r$ coordinate vectors in separate words. For every variant repeat $n_i$ words with reports from $i$ through $i+b_i-1$. Average the doubled signs over copies and depths. As in~\eqref{eq:mult} the mean vector is a positive multiple of $u_i$. The multiplier is at least $e^{-L_0/2}$ because deleting factors can only increase the product. The expected total squared error of all normalized estimates is at most
\[
             16r e^{L_0}\sum_i\frac{1}{b_i n_i}
                   \le 16\eps^2/C
\]
by~\eqref{eq:norm}. Markov's inequality gives squared error at most $4\eps^2$ with probability at least $.999$ after increasing $C$. The tensor inequality in Section~\ref{sec:upper} proves prediction. Since $S_*\le k/\sqrt s+2\sqrt s$, the word bound follows.

\smallhead{A family distinguished by tilted inputs.}
Fix all hints at the first basis vector. Reveal the first $\lfloor k/2\rfloor$ true directions equal to that vector. On the remaining $m=\lceil k/2\rceil$ positions take independent uniform signs $\sigma_{ia}$, $1\le a\le\dd$. Set $a_*=32\eps\le.8$, $b_*=.8$, and
\[
 u_i=\left(\sqrt{1-a_*^2/m},\,a_*\sigma_i/\sqrt{m\dd}\right),\qquad
 x_i(\tau)=\left(\sqrt{1-b_*^2/m},\,b_*\tau_i/\sqrt{m\dd}\right).
\]
The hint's squared product $(1-a_*^2/m)^m$ is at least $.36$, and its total squared distance is at most $2a_*^2\le1.28$. For an input indexed by $\tau$, take the known directions on the initial positions. Its signal equals
\[
       \prod_{i=1}^m\left(c-
                 \frac{2a_* b_* D_i'}{m\dd}\right),\qquad
 c=\sqrt{(1-a_*^2/m)(1-b_*^2/m)}+a_*b_*/m,
\]
where $D_i'$ counts mismatches in row $i$. The matched signal $c^m$ is at least $.6$, by monotonicity in $a_*\le b_*$ and $(1-b_*^2/m)^m\ge1-b_*^2$. For $m\ge2$ all factors are nonnegative. For $m=1$ a negative factor only increases the gap. Thus at Hamming error $D'=\sum_i D_i'\ge.38m\dd$ the signal gap from the matched word is at least
\[
 .6(1-\exp[-.76 a_* b_*])>8\eps.
\]
The last inequality follows by concavity from $\eps=1/40$. Maximizing the reported predictor over these finitely many words decodes with mean Hamming error below $.39m\dd$. The tilt $b_*$ is fixed even as the parameter shrinks. Testing only on teacher directions would give a quadratic signal gap.

\smallhead{Information in adjacent comparisons.}
Write $\sigma^{ia}$ for a single flip and $\mathbb L_\sigma$ for the transcript law. For one input, $z_i=\langle u_i,x_i\rangle$ obeys
\[
  \|x_{i,2:r}\|^2\le2(a_*^2/m+1-z_i^2)
\]
by resolving $x_i$ along $u_i$ and its orthogonal complement. A report reaching $j$ unknown positions therefore satisfies
\begin{align*}
 \sum_{i,a}\big(g(\sigma)-g(\sigma^{ia})\big)^2
 &\le\frac{4a_*^2}{m\dd}\sum_{i\le j}\|x_{i,2:r}\|^2
                           \prod_{\ell\ne i,\,\ell\le j}z_\ell^2\\
 &\le\frac{8a_*^2}{m\dd}(a_*^2+1)
 \le C\eps^2/(m\dd).
\end{align*}
We used the single-failure probability from Section~\ref{sec:score}. Binary probabilities lie in $[.25,.75]$, so the conditional relative entropy is at most a constant times the squared signal difference. At a fixed history the compared policies request the same inputs. The likelihood chain rule, summing over flips before averaging over histories under $\sigma$, gives
\[
  \sum_{i,a}\kl(\mathbb L_\sigma\Vert\mathbb L_{\sigma^{ia}})
                \le C N s\eps^2/(m\dd).
\]
Averaging the two-point testing bound over adjacent vertices, then applying Pinsker and Jensen, lower bounds mean Hamming loss by
\[
 \frac{m\dd}2\left(1-\sqrt{\frac{C N s\eps^2}{m^2\dd^2}}\right).
\]
Comparison with the decoder proves $N\gtrsim r^2 k^2/(s\eps^2)$ at every dimension and length. This lower bound also applies when the hint is withheld.
\end{proof}

\section{How much discovery can precede the last batch?}\label{sec:precisionround}

We give the missing upper bound in Theorem~\ref{thm:main}. The products in the following contraction argument are recomputed from the original inputs in a batch. The improved prefix is used only for the output.

\smallhead{A precise last extension.}
Given a starting prefix of true product at least $.8$, extend it by $h$ new directions in a single batch. For each $1\le j\le h$ collect the entire Cartesian array at depth $j$ beyond the prefix with
\[
              n_j=\left\lceil C r\delta^{-2}r^{(h-j)/2}\right\rceil
\]
copies per entry. Contract in order as in~\eqref{eq:contract}. The expected sum of squared contraction noises is at most $4r\sum_j 1/n_j\le C'\delta^2/C$. Markov's inequality bounds it by $10^{-4}\delta^2$ except with probability $.001$, by choice of $C$. The same normalization induction as before gives total squared error at most $.0025\delta^2$. The cost is at most $C''r^{h+1}\delta^{-2}$ for $h\ge1$, and zero for $h=0$. With an empty starting prefix and $h=k$, this proves the sharp one-batch upper bound, including for recommendation.

\smallhead{Scheduling.}
It remains to handle prediction with $t=\Rcap\ge2$. Write $\ell=\log_r(\eps^{-2})$ and
\[
                    x=(k+\ell)/t,\qquad y=x-\ell .
\]
The cost of learning $x$ positions to constant accuracy balances that of learning $y$ positions precisely. Suppose first that $y\ge0$. In the first $t-1$ batches use the constant-accuracy design of Section~\ref{sec:upper} with $H=\lceil x\rceil+1$ and $\lfloor(t-1)/r\rfloor$ enlarged batches. Stop growing once the horizon is reached, storing the first completed word. Otherwise keep the entire prefix, including the last unvalidated draft, after batch $t-1$.

The sum of lost positions $Z$ defined in Section~\ref{sec:upper} is at most $\lfloor(t-1)/r\rfloor/2$ except with probability $.001$. The last available draft has $Z=0$ except with probability at most $.001$ after increasing the absolute constant. Indeed the first batch reaching the horizon, or batch $t-1$ if no earlier batch did, is selected before reading the corresponding extension arrays. The same conditional calculation for the first finish applies. Together with the commitment event this gives probability at least $.996$ of an available prefix with total squared error at most $.005$ and remaining length
\[
 h\le \max(0,k-(t-1)H+(t-1))\le y.
\]
All cost guarantees must hold on bad histories too. Abort with a default if $h>\lfloor y\rfloor$.

In the last batch refine this entire prefix, including the last draft, by the upper procedure in Theorem~\ref{thm:warm}, restricted to its length and with the available number of reports capped accordingly. A positive product above $.99$ suffices. At the same time perform the precise last extension of the old prefix through the remaining $h$ positions. The two procedures do not depend on each other's reports. Total squared error of the concatenated answer is at most $4\eps^2+.0025\eps^2<16\eps^2$ except with probability less than $.01$, including earlier failures.

Since $(t-1)\ell\le k$ in this regime, $tH=O(k)$ and all commitment and refresh bounds still apply. The discovery arrays cost $O(t r^{H})=O(r^2 J)$ and the final extension costs $O(r^{\lfloor y\rfloor+1}\eps^{-2})=O(r r^x)$. Refinement costs at most $CP$, also for a prefix shorter than $s$.

If $y<0$, use all $t-1$ earlier batches to reach the horizon and the last to refine. Now $r^{k/(t-1)}<\eps^{-2}$. A direct use of the rounded construction would spend $O(r^2(t-1)r^{k/(t-1)})$. To see that this still fits the claimed bound, note $k/(t-1)<x$ and hence $r^{k/(t-1)}\le r^x$. The resulting design has cost at most $C(A+P+r^2J)$ in both regimes.

\begin{proof}[Proof of Corollary~\ref{cor:comp}]
For an array with $r^j$ averages, successive contractions require at most $C(r^j+r^{j-1}+\cdots+r)$ arithmetic operations. Enumerating basis suffixes with a radix counter takes amortized constant work per suffix. Each report is accumulated once. Normalizing an estimated direction uses $O(r)$ operations charged to its coordinate measurements. Validation selects the retained length by a scan.

Precompute refresh indices in buckets indexed by the first eligible committed length. Scan each bucket once as the length increases. Shared ranges of earlier inputs and coordinate overrides describe the queries. The cover construction visits a constant number of nodes per scale and $O(H)$ individual commitments per batch. Its $O(k\lambda)$ total overhead is absorbed by the designed budgets, or can be charged to their reserved arrays. A single-batch design needs no refresh bookkeeping. Materializing all dense tokens separately can cost $O(rB_{\rm des})$. Substituting the output vectors into~\eqref{eq:law} proves the evaluation claim. This is an arithmetic upper bound. A bit-complexity optimum or a lower bound on algorithmic runtime is not implied.
\end{proof}

\section{How the positions of the errors matter}\label{sec:distortion}

A bound on the sum $D(v)$ allows concentrated errors. A lower bound on each correlation distributes the loss differently. We analyze both promises. All guarantees below are for prediction and use $M$ or $B/k$ as indicated.

\subsection{Distributed distortion}

\begin{theorem}[A uniform correlation floor]\label{thm:floor}
Take $1\le D_0\le k/4$, $q_0=1-D_0/k$ and
$m_0=\lceil .64 k/D_0\rceil$. Suppose $c_i\ge q_0$ at every position. For one batch the sharp order of both $M_*$ and $B_*/k$ is
\[
       \frac{r^2}{\eps^2}\, q_0^{-2k}
                \frac{m_0^2}{\min(s,m_0)} .
\]
For $t=\min(R,k)$ batches let $h=\lceil k/t\rceil$ and $a_0=\min(h,m_0)$. An upper bound for either cost is
\[
       \frac{C r^2}{\eps^2}\, t^2 q_0^{-2h}
                \frac{a_0^2}{\min(s,a_0)} .
\]
\end{theorem}
\begin{proof}
For a single block of length $h'$ with an earlier prefix of product at least $.9$, set $b=\min(s,h',m_0)$, $b_i=\min(b,h'-i+1)$ and $L_i=q_0^{-(i+b_i-1)}$ at local indices $i$. Each measurement multiplier in the local procedure of Section~\ref{sec:warm} is at least $.9/L_i$. Write
\[
 S=\sum_{i=1}^{h'}L_i/\sqrt{b_i}
      \le C q_0^{-h'}\frac{\min(h',m_0)}{\sqrt b}.
\]
Indeed the last $b$ terms contribute at most $2 q_0^{-h'}\sqrt b$ and the preceding terms form a geometric sum with length factor at most $\min(h',1/(1-q_0))$. Use $\lceil C r S L_i/(\eta\sqrt{b_i})\rceil$ copies per coordinate variant. The conditional expected sum of squared errors is at most $\eta$ for sufficiently large $C$, by the same second-moment calculation. The cost is at most $C'r^2 S^2/\eta$ for $0<\eta<1$, since $S^2\ge h'$.

Divide the horizon into $t$ consecutive blocks of lengths differing by at most one. Use the previously estimated prefix on every word of the next block. Set $\eta=.01\eps^2/t$. For analysis, sum block errors only until and including the first block taking the cumulative error above $4\eps^2$. The incoming product is above $.9$ until then. The expected stopped sum is at most $.01\eps^2$, so the crossing probability is at most $.0025$. The function $a^2/\min(s,a)$ increases in $a$. This proves both upper bounds.

For the one-batch lower bound set all hints to the first coordinate and draw the first $k-m_0$ directions independently as $(q_0,\sqrt{1-q_0^2}\,V_i)$ with $V_i$ uniform on $S^{r-2}$. The largest eigenvalue of each second-moment matrix is $q_0^2$ since $q_0\ge.75$. On the last $m_0$ positions use the tilted family of Section~\ref{sec:warm}. Its correlations are at least $\sqrt{1-.64/m_0}\ge q_0$. The analyst can use the true initial directions for testing after the experiment. The learner chooses its words before these directions are revealed. Therefore each summed squared difference for a suffix report in that argument gains a factor at most $q_0^{2(k-m_0)}$ after averaging the prefix. A word contributes at most $\min(s,m_0)$ such reports. Since $m_0 D_0/k\le .89$ and $q_0\ge.75$, $q_0^{-2m_0}$ is absolutely bounded. Also $k-m_0+1\ge.36k$. The same Hamming comparison proves both matching lower bounds.
\end{proof}

For $1\ll D_0\ll k$ the one-batch attenuation factor is $\exp((2+o(1))D_0)$ and the effective tail length is of order $k/D_0$. The local $r^2k^2/(s\eps^2)$ lower bound still holds in every number of batches since the tilted family with $m=\lceil k/2\rceil$ fits the promise for $D_0\ge1$ and $k\ge4$. In the last assertion one needs $1-.64/m\ge(1-1/k)^2$, which holds for $k\ge4$.

\subsection{Concentrated distortion}

\begin{proposition}[Unknown locations of almost orthogonal factors]\label{prop:concentrated}
Suppose $k\ge2$, $2\le D_0\le k$, all $c_i>0$ and $D(v)\le D_0$. Put $a=\min(\lfloor D_0\rfloor-1,\lfloor k/2\rfloor)$. The one-batch cost $C_*=M_*$ or $B_*/k$ satisfies
\[
 \frac{c r^2}{\eps^2}\binom{k-1}{a}(r-1)^a
 \le C_* \le
 \frac{\operatorname{poly}(k,r)}{\eps^2}
       \left(\frac{e k(r-1)}{D_0}\right)^{D_0}
       \log\frac{2kr}{\eps}.
\]
In particular $\log C_*=\Theta(D_0\log(e k r/D_0)+\log(1/\eps))$. For $1\ll D_0\ll k$ at fixed $r,\eps$, $\log C_*=(1+o(1))D_0\log(k/D_0)$.
\end{proposition}
\begin{proof}
\smallhead{The hidden positions.}
Take all hints equal to the first basis vector. Draw a uniform $a$-subset of the first $k-1$ indices. Use independent uniform unit directions in the orthogonal complement on these indices, leaving the others equal to their hints. The zero correlations are interpreted as a limit of positive ones below. Use the final tilted family of Section~\ref{sec:warm} with $m=1$, so total distortion is at most $a+.64$. For a fixed input let $p_i=x_{i,1}^2$. The expected squared prefix signal is bounded by
\[
 \binom{k-1}{a}^{-1}(r-1)^{-a}
 \sum_{|S|=a}\prod_{i\in S}(1-p_i)\prod_{i\notin S}p_i
 \le \binom{k-1}{a}^{-1}(r-1)^{-a}.
\]
The sum is a probability. Give the analyst the prefix after the batch. Only a depth-$k$ report can distinguish a terminal flip. Replace the orthogonal directions by directions of correlation $\xi>0$ with independent uniform tangent parts, and let $\xi$ decrease to zero in the averaged squared-signal bound. For every $\xi$ the Hamming lower argument applies and the fixed-query expectation converges by bounded convergence, also over the seed. This proves the stated lower bound, including the case $k=2$ where the power of $r$ already increases by one.

\smallhead{A design with biased coordinate sampling.}
At each position draw independently from an orthonormal basis starting with the hint. Give its first element probability $1-\theta$ and all others probability $\theta/(r-1)$ with $\theta=\min(D_0/k,(r-1)/r)$. Let $Q_i$ be the second-moment matrix, $\nu=\theta/(r-1)$. Query independent such words separately for every terminal length $j$. At length $j$ the squared $L^2$ distance between signal functions equals the squared Frobenius distance of their transformed tensors
\[
       T_j(u)=\bigotimes_{i\le j}Q_i^{1/2}u_i.
\]
For every true teacher and prefix,
\[
       \|T_j(u)\|^2\ge L^2:=(1-\theta)^{k-D_0}\nu^{D_0}.
\]
Indeed each squared factor norm is $(1-\theta)c_i^2+\nu(1-c_i^2)$, and concavity of the logarithm gives its chord bound. Using $j\le k$ and $D(v)\le D_0$ proves the display. If $D_0\le k/2$, $L^{-2}\le(e k(r-1)/D_0)^{D_0}$. The same inequality holds above $k/2$ until $\theta$ reaches $(r-1)/r$. At the cap $L^{-2}=r^k$ and the bound holds by monotonicity of $(e k(r-1)/D_0)^{D_0}$ for $D_0\le k$. In all cases $\nu^{-1}\le Ckr$.

If all transformed prefix tensors of a candidate teacher differ from truth by at most $\zeta\le L/4$, their normalized versions differ by at most $2\zeta/L$. Hence the inner product of every pair of corresponding normalized prefix tensors is at least $1-2\zeta^2/L^2>0$. Taking ratios of successive inner products gives the same lower bound at each normalized factor. Applying $Q_i^{-1/2}$ and normalizing again costs at most a factor $2/\sqrt\nu$, since the inverse image of a normalized transformed direction has norm at least one. Thus the sum of squared directional errors is at most $16k\zeta^2/(L^2\nu)$. Choose $\zeta=\eps L\sqrt{\nu/k}/2$.

For completeness, cover the full product of spheres in maximum per-position distance by a net of mesh $\zeta/(16k)$ and size at most $(Ck/\zeta)^{kr}$. Some member has signal errors at most $\zeta/16$ by telescoping. For each candidate and length consider the difference of its squared loss against $2Y$ and the true teacher's squared loss. This difference has expectation $d_j^2=\|T_j(u')-T_j(u)\|^2$, absolute value at most a constant and second moment at most $C d_j^2$ by factorization. Bernstein's inequality and a union bound ensure that all empirical differences deviate by at most $d_j^2/2+\zeta^2/64$ using
$C\zeta^{-2}(kr\log(Ck/\zeta)+\log(200k))$ words per length. The true teacher's losses are unknown. Select a net member minimizing its maximum empirical excess over the best net member at each length. The close member has maximum excess at most $.04\zeta^2$, whereas any member with some $d_j>\zeta$ has excess above $.4\zeta^2$. This proves the upper bound and requires only one sign per word. The search may be expensive. The logarithmic statements follow from the binomial estimates $(n/a)^a\le\binom na\le(en/a)^a$ and, for comparable $a,n$, the central binomial estimate.
\end{proof}

The second proposition rules out replacing $\mathcal L(v)$ by $D(v)$ in the one-batch bound with a dimension- and length-independent constant. The complete multi-batch interpolation for concentrated distortion remains open.

\section{Which benefits survive dependent reports?}\label{sec:noise}

Keep the probabilities~\eqref{eq:law}, input domain and independent words. Change only the joint distribution on the depths of a word. Three mechanisms give different conclusions.

\subsection{A sufficient spacing rule}

Suppose any requested depths at pairwise distance at least an integer $\tau\ge1$ have conditionally independent reports, given the word, teacher and past. The unassisted prediction upper bound~\eqref{eq:main} remains valid on replacing $A$ by $\tau A$ and $P$ by
\[
                 P_\tau=\frac{r^2}{\eps^2}
                  \left(\frac{k^2}s+k\tau\right).
\]
One may cap $\tau$ at $k$. In the warm upper bound use $C e^{L_0} P_\tau$.

Indeed, for each refresh of width $w$ use depths spaced $\tau$ apart starting at $i$, taking $b_w=\min(s,1+\lfloor(w-1)/\tau\rfloor)$ reports. The mean multiplier in~\eqref{eq:mult} is still bounded below. In~\eqref{eq:refreshcost} use $w/b_w\le\tau+w/s$. This gives $O(\tau\lambda^2+k/s)$ by the same four sums. All other discovery words use one sign. For warm refinement take $b_i=\min(s,1+\lfloor(k-i)/\tau\rfloor)$, giving $S_*\le k/\sqrt{s}+2\sqrt{k\tau}$. Even under only conditional covariance decay $|\Cov(Y_i,Y_j)|\le C_0 e^{-|i-j|/\tau}$ this last warm bound survives up to a constant depending on $C_0$, since a spaced sum has variance $O_{C_0}(b_i)$ by a geometric series. That variance calculation alone does not justify exponential concentration for every refresh.

For fixed $\tau$ the independent model belongs to the spacing class. Its lower bounds and the spaced construction give the same orders in the worst case over that class. A universal substitution $s\mapsto\min(s,k/\tau)$ for each service does not follow.

\subsection{Long dependence that can be removed}

Here is the simulation from the revised recurrent manuscript~\cite{companion}. For each word draw a fresh centered vector $Z$ of known law, independent of the inputs and teacher, with $|Z_h|\le b<1/2$. Conditional on this vector use independent signs of means $g_h/2+Z_h$. Choose independent fair $\xi_h$ for $h>0$ and set $\xi_0=1$. Input $\xi_{i-1}\xi_i x_i$ and decode $\xi_hY_h$ at depth $h$. Conditional on $Z$, averaging over the independent flips and discarding them gives the independent service~\eqref{eq:law}. This proves all upper bounds.

Conversely, independent signs of means $g_h/[2(1-b)]$ can simulate this service. Draw $Z$ and independently at each depth retain the stronger sign with probability $1-b$, otherwise drawing a sign of mean $Z_h/b$. Use the identity at $b=0$. The stronger signs still have probabilities bounded away from zero and one, so all squared-difference, entropy and score bounds for the independent lower proofs change only by constants depending on $b$. The target remains~\eqref{eq:law}. For example a common fair sign times $1/4$ gives covariance $1/16$ across all depths. Independent copies of such a common offset within successive blocks of length $\tau$ give exact finite range as well. Both services preserve the original rates.

\subsection{Fully propagating noise can remove the alignment barrier}

\begin{theorem}[One trajectory of products]\label{thm:trajectory}
For each word draw $Y_0$ of mean $1/2$ and signs $U_i$ of means $\langle u_i,x_i\rangle$, all mutually independent. Return the requested entries of $Y_h=Y_0\prod_{i\le h}U_i$. For $2\le s\le k$ the sharp uniform prediction cost is
\[
               M_*\asymp B_*/k\asymp
                      \frac{r^2 k^2}{s\eps^2}
\]
even with one batch. For $s=1$ this is exactly the original observation protocol, whose rate is given by Theorem~\ref{thm:main}.
\end{theorem}
\begin{proof}
The marginal means are exactly $g_h/2$. However $Y_{i-1}Y_i=U_i$ for $i\ge2$. Group the positions into sets of at most $\lfloor s/2\rfloor$ elements. Request both depths for each position in the group, using just depth one for position one and removing duplicates. Probe all positions in a group with the same coordinate vector, using arbitrary inputs elsewhere. For each axis use $\lceil C r k/\eps^2\rceil$ words per group. Estimate each direction from the adjacent products, doubling the first response, then normalize. The expected total squared error is at most $C'\eps^2/C$ by~\eqref{eq:norm}. Markov gives the required upper guarantee.

For the lower bound order the requested depths. The first report has the original mean, and subsequent products of consecutive requested reports are independent signs whose means are products over the intervening intervals. They use disjoint latent signs. For any such interval with product $g$, Section~\ref{sec:score} gives
\[
       \|\nabla g\|^2\le (16/15)
        \sum_i a_i\prod_{\ell\ne i}(1-a_\ell)
            \le (16/15)(1-g^2).
\]
The last comparison bounds the probability of exactly one failure by that of at least one. Known positions can only attenuate the product. The score trace per report is thus bounded even with denominator $1-g^2$. At deterministic outcomes the realized score is zero and both smooth outcome probabilities have zero gradient. The spherical argument for a bounded number of positions has the same bound with coefficient one. Consequently Corollary~\ref{cor:precision} remains valid and suffices whenever $\eps$ is bounded below by an absolute constant.

To see the full accuracy dependence use the Cartesian prior on the final $m$ positions of Section~\ref{sec:score}. A uniformly successful predictor determines a teacher in the prior support within $3\eps$ of the true probability function on all words. Indeed choose a finite $\eps/10$ net of that support in the uniform probability metric. For every pair choose a word witnessing their maximum difference. Minimize maximum deviation from the predictor on these finitely many tests over the net. Comparing with the approximant to the true teacher proves the assertion.

Write $\alpha_i$ for the angle between corresponding true and recovered directions. Each is at most $2\arcsin(1/4)$. If $D=(\sum_i\alpha_i^2)^{1/2}>0$, take test inputs at angles $.8\alpha_i/D$ away from the truth in the plane of the two directions, on the side opposite the recovered one. Use true inputs at zero angles. The true product is at least $1-.8^2/2=.68$. The recovered product is positive and its ratio to the true product is at most $e^{-.8D}$, by integrating the derivative $-\tan t\le-t$ of $\log\cos t$ between the two angles to each test input. Thus $.68(1-e^{-.8D})\le12\eps$, giving $D\le30\eps$. Total squared error in the cap coordinates is at most $D^2$. For $m\dd\ge4$ Lemma~\ref{lem:weighted} implies
\[
       c m^2\dd^2/\eps^2\le C(m\dd^2+Ns).
\]
For sufficiently small absolute $\eps$ the prior term is absorbed.

Finally when $m\dd<4$ both $r,k$ are bounded. Fix the first $k-1$ directions and separate two possible last directions by angle $16\eps$. A terminal test in the direction of their difference separates the probabilities by $2\sin(8\eps)/4>2\eps$. Even revealing all latent signs on each word reaching the end gives squared Hellinger distance at most $C\eps^2$ per word. Indeed the vector of square roots of the last sign probabilities is $(\cos(t/2),\sin(t/2))$ with $t=\arccos\langle u_k,x_k\rangle$. This angle changes by at most $16\eps$, by spherical distance after embedding an input of norm below one into one extra dimension. Conditional affinities multiply as a lower bound along a padded adaptive tree, giving squared Hellinger distance at most $CN\eps^2$ overall. Testing therefore requires $N\gtrsim\eps^{-2}$. This completes the lower bound.
\end{proof}

This trajectory never resamples an earlier factor. It illustrates why propagation alone cannot force an order $k^2$ word cost independent of $s$. A process whose first failure permanently sets every later binary report to failure would require nonincreasing success probabilities. In~\eqref{eq:law} one can choose a first factor $-1$ and a second factor $-1$, so the probabilities increase from $.25$ to $.75$. A literal absorbing cascade changes the experiment.

\section{Relation to other experiments and limitations}\label{sec:discussion}

\smallhead{Prefix information.}
In the combination lock of Kausik et al.~\cite{kausik}, a noisy click can occur only on a correct prefix. Barnea, Levy and Mansour~\cite{barnea} obtain a horizon-over-phases obstruction from an absorbing state that reveals failure. In the present model, restricting teachers and inputs to coordinate vectors gives a correct-prefix indicator in the mean signal. Real inputs instead allow arbitrarily small losses over many positions. This feature makes the cost of maintaining alignment visible even with full reporting. In cascading bandits~\cite{cascade}, a stopping rule determines which base-arm outcomes are seen. Here the response at a chosen depth is a fresh noisy product over all preceding positions. The stopping tests of Section~\ref{sec:causal} exist only in the proof.

\smallhead{Adaptive experiments.}
The role of information acquired under an adaptive policy is well established in active sensing~\cite{castro} and control~\cite{lqr}. The particular difficulty here is that the number of useful later reports about an early factor depends on the learner's current inputs. The relative and absolute tests in Lemma~\ref{lem:nesting} control this dependence, while the harmonic estimate~\eqref{eq:harmonicsum} accounts for all cuts simultaneously within one generation of intervals. The round term itself has close precedents in parallel search~\cite{rounds}, and the use of validation to reverse errors in a search has a long history~\cite{noisy}.

\smallhead{Scope and open questions.}
The one-batch dependence on dimension is sharp. When the number of batches grows, the powers of $r$ in the discovery term still differ in the upper and lower bounds. The hint promises have different geometry, with an exact one-batch order for a uniform floor and a logarithmic characterization under concentrated distortion. A sharp multi-batch interpolation would require further work. The present claims concern an active experiment and exact sampling laws. The estimates do not supply numerical budgets at which a verifier design becomes useful for training a language model.

\appendix
\section{The price of resolving the last direction}\label{app:round}

This proof strengthens the signed averaging method of~\cite{companion}. We sum the cost of changing one random sign at the last position, with earlier observations generated by the unmodified teacher. Charging a fractional amount for each possible depth avoids an extra power of $r$ from an integer cutoff.

\begin{proposition}\label{prop:round}
For $1\le R\le k$, each of $M$ and $B/k$ is at least
$cR(r^{k+1}/\delta^2)^{1/R}$, with the constant convention of Theorem~\ref{thm:main}.
\end{proposition}
\begin{proof}
Fix the seed initially and pad to $R$ batches. Take $u_1,\ldots,u_{k-1}$ independent uniform spherical directions. For prediction take
\[
       u_k=(\sqrt{1-a^2},a\sigma/\sqrt D),\quad
       D=r-1,\quad a=32\eps,
\]
where $\sigma\in\{-1,1\}^D$ has independent fair signs. For advantage use $D=r$ and $u_k=\sigma/\sqrt r$ instead. Write $\mu$ for this product prior. Compare each teacher with the teacher obtained by flipping the single final bit $\sigma_l$, denoted by a superscript $l$. Let $\mathcal V$ be total variation of the two transcript laws averaged over the reference teacher and a uniform $l$, including the seed.

\smallhead{A necessary change.}
For prediction the analyst knows $u_1,\ldots,u_{k-1}$. Use these as inputs, and at $k$ use $(0,\tau/\sqrt D)$ for each sign pattern $\tau$. An error on more than $D/8$ signs decreases the matched signal by more than $8\eps$. Maximizing the given predictor thus gives expected Hamming loss at most $.135D$. The adjacent testing bound implies $\mathcal V\ge .73$.

For advantage let $h_l=(\prod_{j<k}\langle u_j,X_j\rangle)X_{k,l}$ at a fixed transcript. Then $\sum_l h_l^2\le1$. By pairing teachers under the flip and using Cauchy--Schwarz with the sum of their two transcript measures,
\[
 |\E \sigma_l h_l|
   \le \left(\E_{\mu}\TV(\mathbb L_u,\mathbb L_{u^l})
                        \ \E h_l^2\right)^{1/2}.
\]
Indeed the squared difference of two densities divided by their sum is at most their absolute difference, and averaging the two second moments gives $\E h_l^2$. Summing and dividing by $\sqrt r$ yields $4\gamma\le \E g_k(X)\le\sqrt{\mathcal V}$. Recommendation implies advantage as in Section~\ref{sec:model}.

\smallhead{Conditional comparisons.}
At a fixed history let $K(u,y)$ be the kernel of the next answers, with $K^l$ evaluated under the flipped teacher at that same history. The chain of hybrids changing one batch at a time, with preceding batches from the reference law and subsequent kernels from the alternative, gives
\begin{equation}\label{eq:hybrid}
 \mathcal V\le
 \sum_{\rm batches}\E_{\mu,\text{reference history}}
       \frac1D\sum_l\TV(K,K^l).
\end{equation}
Future answer-dependent decisions cannot increase a difference of incoming measures. In particular the incoming density in each summand is common to all $l$.

For fixed $\sigma$ let $Q_i$ integrate over the spherical directions strictly after $i$ against the prior, leaving all answers fixed. Here $0\le i\le k-1$ and $Q_{k-1}$ is the identity. A signed density $f$ of level $i$ can depend on the first $i$ directions and arbitrarily on $\sigma$. Use $\|\cdot\|_1$ for integration against $\mu$ and summation over any answers present. Write $n_j$ for the number of words in the batch reaching depth $j$. Decompose
\[
     fK=Q_i(fK)+\sum_{j=i+1}^{k-1}(Q_j-Q_{j-1})(fK).
\]
The first term costs at most $\|f\|_1$. For $i<j<k$ the level-$j$ term has norm at most
\begin{equation}\label{eq:residual}
             C\min\{1,\sqrt{n_j/r^{j-i}}\}\,\|f\|_1 .
\end{equation}
To prove this, replace reports at all depths $h\ge j$ by fair signs. The replacement kernel has zero difference under $Q_j-Q_{j-1}$. The relative entropy from the actual kernel to this kernel is at most a constant times the sum of squared replaced signals. Conditional on $u_1,\ldots,u_i,\sigma$, each such squared signal averages at most $r^{-(\min(h,k-1)-i)}$. A word has at most one observation per depth, so its tail sum is at most $3r^{-(j-i)}$, uniformly in $r$. Use Pinsker, Jensen and contraction of the two projections, then integrate against $|f|$.

In contrast, the contribution to~\eqref{eq:hybrid} per incoming signed term is bounded in absolute value by
\begin{equation}\label{eq:terminal}
  C\min\left\{1,\sqrt{\frac{n_k\delta^2}{r^{k+1-i}}}\right\}\|f\|_1 .
\end{equation}
Only terminal signs can change. For a fixed last input the average over $l$ of the squared change of its inner product is at most $C\delta^2/r^2$, since the squares of the input coordinates sum to at most one. The remaining unknown prefix contributes $r^{-(k-1-i)}$. This proves the bound by the same kernel comparison, averaging over $l$ before the square root. No posterior independence is used in either estimate.

\smallhead{Weights.}
Put $\beta=1/4$. For words take $p_j=1$. For tokens take $p_j=(j!/k^j)^{2\beta R/k}$, $0\le j\le k$. Assign the weights
\[
        w_i=r^{\beta i}p_i\quad(0\le i<k),\qquad
        w_*=(r^{k+1}/\delta^2)^\beta p_k .
\]
A term's charge is its weight times its norm. At each history also deposit the upper bound~\eqref{eq:terminal} multiplied by $w_*$, as a charge that persists to the end. Thus $w_*\mathcal V$ is bounded by total accumulated charge.

For a word budget $b$ in this batch we have $n_j\le b$. The sum of the outgoing charges and the deposit is at most $C(1+b)^\beta$ times incoming charge. Indeed
\[
     \sum_{l\ge1} r^{\beta l}\min(1,\sqrt{b/r^l})
           \le C b^\beta
\]
for $b>0$ by splitting at the real value $\log_r b$. Both geometric ratios are bounded away from one uniformly over $r\ge2$. The deposit uses $z=r^{k+1-i}/\delta^2$ and $z^\beta\min(1,\sqrt{b/z})\le b^\beta$.

For a token budget $b$, $n_j\le b/j$. Terms with $j-i<k/(2R)$ cost at most $C r^{\beta k/(2R)}$ in total. For larger differences,
$p_j/p_i\le (j/k)^{2\beta R(j-i)/k}\le(j/k)^\beta$.
The remaining ratios are bounded by a constant times
\[
       z_j^\beta\min(1,\sqrt{b/(k z_j)}),\qquad
                      z_j=r^{j-i}j/k .
\]
Successive $z_j$ grow by at least two, so their sum in this display is $O((b/k)^\beta)$ by the same split. For the deposit use $n_k\le b/k$ and $p_k/p_i\le1$. The one-batch multiplier is bounded by $C(r^{k/(2R)}+b/k)^\beta$.

\smallhead{Adaptive budgets.}
Start with density one, charge one. At a history bound the future multiplier by the largest over children before summing their charges. An earlier deposit stays unchanged and all multipliers can be chosen at least one. Backward induction thus bounds the total by the largest product on a path. Using the pathwise budget and arithmetic--geometric mean, then averaging over seeds, gives respectively
\[
 w_*\mathcal V\le C^R(1+M/R)^{\beta R},\qquad
 w_*\mathcal V\le C^R(r^{k/(2R)}+B/(kR))^{\beta R}.
\]
Since $p_k\ge e^{-2\beta R}$, both statements yield the proposition when $z=(r^{k+1}/\delta^2)^{1/R}$ is large enough, using $r^{k/(2R)}\le\sqrt z$. If $z$ is bounded, $Rz=O(k)$ is covered by Corollary~\ref{cor:precision}. This completes the proof.
\end{proof}

When $R>k$, $\Rcap=k$ and $\Rcap(r^{k+1}/\delta^2)^{1/\Rcap}\le r^2 k/\delta^2\le P$. For $R=1$, the quantity $r^{k+1}/\delta^2$ dominates $A+P$ up to an absolute factor. Combining Proposition~\ref{prop:round}, Proposition~\ref{prop:causal}, Corollary~\ref{cor:precision} and the local family of Section~\ref{sec:warm} with Sections~\ref{sec:upper} and~\ref{sec:precisionround} proves Theorem~\ref{thm:main}.

\section{A stronger dimension bound for short advances}\label{app:tangent}

The signed argument preserves the exponential base regardless of the size of an advance. A spherical gradient argument gives an additional factor for large local dimension. In particular it identifies regimes in which all constants can be taken uniformly in $r$.

\begin{proposition}\label{prop:tangent}
For $1\le R\le k$ put $H_*=k/R$. For either $C_*=M_*$ or $B_*/k$,
\[
            C_*\ \ge\ c\,\frac{r J}{H_*^{\,2-2/R}} .
\]
The constant is absolute for prediction and recommendation and may depend on $\gamma$ for advantage.
\end{proposition}

\begin{proof}
A word budget $M$ implies a token budget $kM$. It suffices to prove the token bound. Use the prior, terminal bit comparisons and notation $\mathcal V$ of Appendix~\ref{app:round}. Put $h=H_*$, $a=r e^{-1/(2h)}\ge2/\sqrt e$ and introduce an arbitrary positive scale $L$. If the cost in tokens of batch $b$ is $B_b$, define the predictable factors
\[
    w_0=1,\qquad
    w_t=\prod_{b=1}^t (1+B_b/(b h L))^{-1}.
\]
At a fixed seed and answer history each $B_b$ is constant when differentiating in the teacher. We have on every path
\[
       \frac1{w_t}\le\frac1{w_R}
        \le \frac{(R+B/(R h L))^R}{R!}
        \le \big(e(1+B/(R k L))\big)^R=:W .
\]
The middle inequality follows by replacing each $b$ in the numerator $b+B_b/(hL)$ by $R$ and using arithmetic--geometric mean.

\smallhead{Discounted products.}
For $0\le j\le k-1$ let $Z_t(j)$ be the supremum of
\[
              \E\, w_t\prod_{i\in S}\langle u_i,x_i\rangle^2
\]
over deterministic subsets $S$ of $j$ spherical positions and all unit-ball inputs chosen from the seed and history through time $t$. Define $A_t=\max_{0\le j<k} a^j Z_t(j)$. Thus $A_0=1$. For a spherical position $i<k$ write $I_t(i)$ for the expected squared tangent likelihood score through batch $t$, weighted by $w_t$. Because the new factor in $w_t$ is predictable, the mixed score term has mean zero and the earlier contribution is at most $I_{t-1}(i)$.

For a report at depth $j\ge i$ the conditional tangent trace at $i$ is bounded by a constant times the product of squared correlations through $\min(j,k-1)$ with $i$ removed. There are at most $B_b/j$ such reports at depth $j$ in batch $b$, and
$w_b B_b/j\le w_{b-1}\,b h L/j$. Average the products over the eligible words in that batch. Choosing the word with the largest true product would incorrectly allow the bound to depend on the hidden teacher. This average is realized by an auxiliary index drawn uniformly from the eligible words at that history, independently of the teacher given the history. Such randomization is allowed by the supremum defining $Z_{b-1}$ by averaging fixed random seeds. Use zero at an empty depth. Since $\sum_{j=i}^k a^{-(\min(j,k-1)-1)}\le C a^{-(i-1)}$, we obtain
\begin{equation}\label{eq:momentI}
 I_t(i)\le C L a^{-(i-1)}
            \sum_{b=1}^t \frac{b h}{i} A_{b-1}.
\end{equation}

Take an admissible set $S$ of size $j\ge1$, let $i=\max S\ge j$, and denote its expected weighted product by $z$. At a fixed history the remaining factors and $w_t$ are constant in $u_i$. On $S^{r-1}$ the function $f(u)=\langle u,x_i\rangle^2$ satisfies
$\Delta f=2\|x_i\|^2-2rf$ and $\|\nabla f\|^2\le4 f$. Integrate by parts against the reference likelihood. Since the remaining factors are bounded by one, Cauchy--Schwarz gives
\[
         r z\le Z_t(j-1)+\sqrt{z I_t(i)},\qquad
         \sqrt z\le \sqrt{Z_t(j-1)/r}+\sqrt{I_t(i)}/r.
\]
In particular, for $j\ge th/2$, use~\eqref{eq:momentI} with $b h/i\le2$ to obtain
\[
 \sqrt{a^jZ_t(j)}
 \le e^{-1/(4h)}\sqrt{a^{j-1}Z_t(j-1)}
     + C\sqrt{(L/r)\sum_{b=1}^t A_{b-1}}.
\]
For $j<th/2$ use $Z_t(j)\le1$. The geometric series in $j$ sums to at most $C h$. Consequently, with sufficiently large absolute $K$ and
\[
             D=K h^2 L/r,\qquad D\ge 8 a^{h/2},
\]
induction gives $A_t\le D^t$. Indeed the squared bound at time $t$ is at most
\[2a^{th/2}+C h^2(L/r)\sum_{b=1}^t D^{b-1}\le D^t.\]

\smallhead{Final comparisons.}
As in~\eqref{eq:terminal}, squared changes at the last position, averaged over flips, cost $C\delta^2/r^2$ times the squared prefix products. The expected sum of the latter over terminal reports at step $b$ is at most
$W L Z_{b-1}(k-1)$ since $w_b B_b/k\le w_{b-1}L$, using the same uniform-index argument. Pinsker, Jensen and~\eqref{eq:hybrid} therefore give
\[
 \mathcal V^2\le
 C\frac{\delta^2}{r^2}W L a^{-(k-1)}
           \left(\sum_{b=1}^R D^{(b-1)/2}\right)^2
 \le C'\,\frac{\delta^2 W D^R}{h^2 a^k}.
\]
Choose $D=c_0(a^k h^2/\delta^2)^{1/R}$ and $L=rD/(K h^2)$, where $c_0>0$ is small enough that $B\le RkL$ would contradict the necessary lower bound on $\mathcal V$. The condition $D\ge8a^{h/2}$ holds whenever $a^h$ exceeds a sufficiently large constant. Otherwise $r$ and $h$ are both bounded, so the local term $P$ suffices since $\delta^{-2/R}\le\delta^{-2}$. Finally $a^h=r^h/\sqrt e$. Substitution proves the claim.
\end{proof}

\smallhead{An exact regime at growing dimension.}
When $H_*$ is a bounded integer and $\delta=1$, the upper extension cost of Section~\ref{sec:upper} is $O(Rr^{H_*+1})$, since $H=H_*+1$. The new lower bound matches it with constants depending only on the bound on $H_*$ and on $\gamma$ when appropriate. More generally the rounded upper discovery cost for prediction is $O(Rr^{1+\lceil x\rceil})$ for $x=(k+\log_r(\eps^{-2}))/R$. The gap for large, nonintegral advances remains.

\end{document}